\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx,booktabs,longtable,array,calc}
\usepackage{microtype}
\usepackage{caption,float}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\usepackage{xurl}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\newtheorem{theorem}{Theorem}
\hypersetup{pdftitle={R(3,6): Two short proofs},pdfauthor={Wang Mite}}
\title{Two Short Proofs of the Upper Bound $R(3,6)\leq18$\\[.35em]\large Red-Edge Matching and X-Line Capacity}
\author{Wang Mite\\\small Independent Researcher, China}
\date{Preprint v1.1 --- 15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We present two short, structurally different proofs of the classical eighteen-vertex upper bound for \(R(3,6)\). After a self-contained reduction to a five-regular red graph, the first proof takes a red edge as its root, forces exactly three disjoint red edges between the two associated black four-cliques, and uses the two unmatched vertices to construct a black six-clique. The second proof starts from a black edge with a unique common red neighbour. Counting singleton components of combined neighbourhood labels for two black four-cliques (the corresponding unique red attachments, called X-lines) gives a capacity inequality that forces the remaining seven-vertex red graph to be the disjoint union of a five-cycle and an edge. A nine-vertex Ramsey bound then supplies the final black six-clique. Neither upper-bound proof requires an exhaustive graph search or a classification of critical graphs. The contribution concerns proof structure and reusable methods, not a new Ramsey number value.
\end{abstract}


\section{Setting and purpose}\label{setting-and-purpose}

Let \(R(s,t)\) denote the least order of a complete graph whose every red--black edge colouring contains a red \(K_s\) or a black \(K_t\). Red means adjacency in the ordinary graph, and black means non-adjacency. A black \(K_j\) is a set of \(j\) pairwise black-adjacent vertices, or an independent set of size \(j\) in the red graph. Write \(N(v)\) for the red neighbourhood of \(v\) and \(d(v)=|N(v)|\) for its red degree. In the absence of red triangles, every red neighbourhood is entirely black.

The exact value \(R(3,6)=18\) was established by Kéry in 1964 \cite{ref1,ref2}. Cariolaro gave a short elementary proof in 2007 \cite{ref3}. Graver and Yackel studied this value using enumerative graph-theoretic methods \cite{ref7}. Uzikov's 2020 thesis, Section 7, presents a simplification based on single and double neighbourhood labels \cite{ref6}. Kejriwal's 2026 preprint \emph{Small Ramsey numbers in Lean} reports a machine-checked variant of Cariolaro's argument, with no computer search in the upper-bound proof \cite{ref4}. The reduction to five-regularity and bounds on common red neighbours are closely related to these earlier arguments. We do not claim a new determination of the Ramsey number, the first computer-free proof, or the first formalization.

Our aim is to examine how the upper-bound argument can be organized around a concentrated structure and a short chain of deductions, and to identify mechanisms useful for further Ramsey research. We assess brevity together with prerequisites, structural clarity, branching and the number of objects a reader must track, rather than defining simplicity solely by a character count.

\begin{theorem}\label{thm:main} Every red--black colouring of \(K_{18}\) contains a red triangle or a black \(K_6\). Equivalently, \(R(3,6)\leq18\).\end{theorem}

\section{Shared preliminary arguments}\label{shared-preliminary-arguments}

We use stable labels L1--L4 for the common lemmas, which may also serve subsequent technical notes and the planned survey. Suppose for a contradiction that \(G\) is an eighteen-vertex red--black complete graph with neither a red triangle nor a black \(K_6\).

\subsection*{L1. Small Ramsey bounds}\label{l1.-small-ramsey-bounds}

Only the bounds \(R(3,3)\leq6\), \(R(3,4)\leq9\) and \(R(3,5)\leq14\) are needed. We include proofs for completeness.

In a colouring on six vertices, three of the five edges incident with a chosen vertex have the same colour. An edge of that colour between their other endpoints completes a triangle of that colour; if none exists, the three endpoints form a triangle of the other colour. Thus \(R(3,3)\leq6\).

On nine vertices with neither a red triangle nor a black \(K_4\), each red degree is at most three, since four red neighbours would form a black \(K_4\). It is also at least three: otherwise at least six black neighbours contain a black triangle by the six-vertex bound, and together with the original vertex form a black \(K_4\). All red degrees are therefore three, but their sum \(9\times3=27\) is odd, contradicting the handshaking lemma. Hence \(R(3,4)\leq9\).

On fourteen vertices with neither a red triangle nor a black \(K_5\), each vertex has at most four red neighbours and thus at least nine black neighbours. Among the latter, the nine-vertex bound gives a black \(K_4\) extending with the vertex to a black \(K_5\). Hence \(R(3,5)\leq14\).

\subsection*{L2. Every hypothetical eighteen-vertex counterexample is five-regular}\label{l2.-every-hypothetical-eighteen-vertex-counterexample-is-five-regular}

Every red degree in \(G\) is at most five, since six red neighbours form a black six-clique. It is at least four, since a vertex of red degree at most three has at least fourteen black neighbours, among which L1 supplies a black five-clique extending to a black six-clique. Thus all red degrees are four or five.

Suppose \(d(v)=4\). Put \(S=N(v)\) and let \(M\) consist of its thirteen black neighbours. The set \(S\) is a black four-clique. The set \(M\) has neither a red triangle nor a black five-clique. Every red degree inside \(M\) is at most four, since five red neighbours would form a black five-clique, and at least four, since otherwise at least nine black neighbours within \(M\) would contain a black four-clique extending to a black five-clique. Hence the red graph on \(M\) is four-regular. No uniqueness theorem for the thirteen-vertex critical graph is needed.

Take \(b\in S\). Since \(S\) is black and \(d(b)\geq4\), besides \(v\) it has at least three red neighbours \(p,q,r\) in \(M\). They are pairwise black as red neighbours of \(b\). Each already has four red edges inside \(M\) and one to \(b\), so none can have a red edge to \(S\setminus\{b\}\). The three vertices \(p,q,r\) together with the three members of \(S\setminus\{b\}\) form a black \(K_6\), a contradiction.

Consequently every hypothetical counterexample satisfies

\[d(v)=5\qquad(v\in V(G)).\]

\textbf{The two routes.} Several theoretical routes are available for excluding a hypothetical five-regular counterexample on eighteen vertices. Taking into account brevity, structural clarity and further methodological value among the proofs we have examined, we select two particularly concise and representative routes for full treatment: red-edge matching and X-line capacity. Other valuable routes and their relationships will be discussed systematically in a separate survey. Both proofs use the following common entry through a black edge with exactly one common red neighbour; after that, neither uses the conclusion of the other.

\subsection*{L3. A black edge has one or two common red neighbours}\label{l3.-a-black-edge-has-one-or-two-common-red-neighbours}

For a black edge \(xy\), define \(\lambda(xy)=|N(x)\cap N(y)|\). This is the common-red-neighbour count (called the degree of a black segment in our earlier terminology), not the red degree of a vertex.

If \(\lambda(xy)=0\), the vertex \(y\) is black to all five members of \(N(x)\), so \(\{y\}\cup N(x)\) forms a black six-clique. If \(\lambda(xy)\geq3\), the number of common black neighbours of \(x,y\) is

\[16-|N(x)\cup N(y)|=16-(10-\lambda(xy))\geq9.\]

By L1 they include a black four-clique extending with \(x,y\) to a black six-clique. Thus

\[1\leq\lambda(xy)\leq2.\]

\subsection*{L4. A black edge with exactly one common red neighbour exists}\label{l4.-a-black-edge-with-exactly-one-common-red-neighbour-exists}

Fix a vertex \(u\). Its five red neighbours form a black five-clique. Each has four red edges other than the edge to \(u\), all going to the twelve black neighbours of \(u\). Hence there are exactly \(5\times4=20\) red edges from \(N(u)\) to these twelve vertices.

By L3, each of the twelve vertices receives one or two such edges. If \(s\) receive one, then

\[s+2(12-s)=20,\qquad s=4.\]

Choose one of these four vertices \(z\) and let \(v\) be the unique common red neighbour of \(u,z\). Thus \(uz\) is black, \(uv\) and \(zv\) are red, and \(N(u)\cap N(z)=\{v\}\). Both proofs start here.

\section{First route: red-edge three-matching}\label{first-route-red-edge-three-matching}

\subsection{The matching structure across a red edge (M1)}\label{the-matching-structure-across-a-red-edge-m1}

Root the argument at the red edge \(uv\) and set

\[C=N(u)\setminus\{v\},\qquad D=N(v)\setminus\{u\}.\]

These are disjoint black four-cliques: a common member would form a red triangle with \(u,v\). Also \(u\) is black to all of \(D\), and \(v\) is black to all of \(C\).

For any \(b\in D\), the black edge \(ub\) already has \(v\) as a common red neighbour. By L3, \(b\) has at most one red neighbour in \(C\). The same holds with the two sides exchanged. Hence all red edges between \(C,D\) form a matching, meaning that no two share an endpoint.

By L4, \(z\in D\) and \(z\) is black to all of \(C\), so the matching has at most three edges. If it had at most two, two unmatched vertices of \(D\) together with \(C\) would form a black \(K_6\). There are exactly three matching edges. Let \(a\) be the unique unmatched vertex of \(C\).

The vertex partition is now

\[18=1+1+4+4+8.\]

\begin{figure}[H]
\centering
\includegraphics[width=0.48\textwidth,height=\textheight]{figures/matching.png}
\caption{Core configuration of the red-edge route. The red lines are all red edges among the upper ten vertices; the other pairs among those ten are black. Edges involving the eight remaining vertices are not yet specified.}
\end{figure}

\subsection{The two unmatched vertices force a black six-clique (M2)}\label{the-two-unmatched-vertices-force-a-black-six-clique-m2}

Let \(W=V(G)\setminus(\{u,v\}\cup C\cup D)\), the eight remaining vertices. Apart from \(u\), all four red neighbours of \(a\) lie in \(W\), because \(a\) has no red edge inside \(C\) or to \(D\) or \(v\). Thus

\[T=\{w\in W:aw\text{ is black}\}\]

has exactly four vertices.

Suppose some \(w\in T\) is black to \(z\). From each of the three matching edges choose one endpoint black to \(w\). Such an endpoint always exists, since otherwise \(w\) and the two endpoints of that red edge form a red triangle. The three chosen vertices are pairwise black: pairs on the same side are black, and across the two sides the only red edges are the matching edges, of which we have chosen only one endpoint each. They are also black to both unmatched vertices \(a,z\). Together with the pairwise black vertices \(a,z,w\), they form a black \(K_6\).

Consequently all four vertices of \(T\) must be red to \(z\). Since \(v\) is also red to \(z\), the set \(T\cup\{v\}\) forms a black five-clique. The vertex \(a\) is black to all five, giving the black \(K_6\) \(T\cup\{v,a\}\), again a contradiction.

This proves the upper bound. The completion examines only the four black neighbours of an unmatched vertex within the eight-vertex remainder; it does not determine the entire red graph on that remainder.

\section{Second route: X-line capacity}\label{second-route-x-line-capacity}

This proof uses L1--L4 independently, starting from the same black edge \(uz\) with one common red neighbour. It does not use M1 or M2.

\subsection{Two black four-cliques and a seven-vertex remainder (X1)}\label{two-black-four-cliques-and-a-seven-vertex-remainder-x1}

Root the argument instead at the black edge \(uz\), whose unique common red neighbour is \(v\). Put

\[P=N(u)\setminus\{v\},\qquad Q=N(z)\setminus\{v\},\]

and let \(L\) consist of the remaining seven vertices. Since \(uz\) is black and its only common red neighbour is \(v\), the sets \(P,Q\) are disjoint black four-cliques. The vertex \(u\) is black to \(Q\), and \(z\) is black to \(P\); both are black to all of \(L\). The partition is

\[18=1+1+1+4+4+7.\]

\begin{figure}[H]
\centering
\includegraphics[width=0.60\textwidth,height=\textheight]{figures/x-skeleton.png}
\caption{Two black four-cliques rooted at a black edge with a unique common red neighbour. Red lines indicate known red neighbourhoods; the dashed green line represents the black edge \(uz\). Unspecified edges between the blocks or in the remainder are omitted.}
\end{figure}

There is no black \(K_4\) in \(L\), since it would extend with \(u,z\) to a black \(K_6\). Each \(s\in L\) has at least one red neighbour in each of \(P,Q\). Otherwise, for example if \(s\) were black to all of \(P\), the set \(P\cup\{s,z\}\) would be a black six-clique.

Moreover, \(v\) has no red neighbour in \(P\cup Q\), since any such edge would create a red triangle with \(u\) or \(z\). Its three red edges other than \(vu,vz\) therefore all go to \(L\).

\subsection{X-lines: individual demand and total capacity (X2)}\label{x-lines-individual-demand-and-total-capacity-x2}

The X-line method is a neighbourhood-labelling method with two reference black four-cliques. For each \(s\in L\), use the combined label \((N(s)\cap P,\,N(s)\cap Q)\). Whenever one component is a singleton, call its corresponding unique red attachment an \textbf{X-line}, for convenience. Thus a vertex may contribute one X-line to each block; we count singleton-label incidences between vertices and blocks, not merely the number of vertices possessing them.

Two X-lines to the same black four-clique cannot have the same target. Indeed, suppose \(s,t\in L\) have the same unique red neighbour \(p_0\in P\). Then \(s,t\) are black to one another because they share a red neighbour, and both are black to \(P\setminus\{p_0\}\). Hence

\[(P\setminus\{p_0\})\cup\{s,t,z\}\]

is a black \(K_6\). Each block therefore accommodates at most four X-lines, and the combined capacity is at most eight.

For \(s\in L\), write \(x(s)\) for its number of X-lines, \(r(s)\) for its red degree within \(L\), and \(\epsilon(s)\) for the indicator of \(sv\) being red. As \(s\) is black to \(u,z\), its total number of red edges into the two fours is

\[5-r(s)-\epsilon(s).\]

Each block receives at least one of these edges; if the attachment to that block is not an X-line, it receives at least two. The combined number is therefore at least \(4-x(s)\). Thus

\[5-r(s)-\epsilon(s)\geq4-x(s),\qquad x(s)\geq r(s)+\epsilon(s)-1.\]

Let \(e=e_R(L)\) count the red edges within \(L\). Summing over the seven vertices, each internal red edge is counted twice and the three red edges from \(v\) to \(L\) are counted once. Consequently

\[8\geq\sum_{s\in L}x(s)\geq2e+3-7,\]

which gives the central sparsity bound

\[e_R(L)\leq6.\]

\subsection{The red graph on the seven vertices is a five-cycle and a disjoint edge (X3)}\label{the-red-graph-on-the-seven-vertices-is-a-five-cycle-and-a-disjoint-edge-x3}

The red graph on \(L\) is not bipartite, since the larger side of a bipartition of seven vertices would be a black four-clique. It therefore contains an odd red cycle. A shortest such cycle has length at least five because there is no red triangle, and at most six because there are at most six red edges. It must be a five-cycle. Denote its vertex set by \(H\) and the remaining two vertices by \(p,q\). The five-cycle has no red chord, since a chord would create a red triangle. It also has no black triangle, since a five-cycle has independence number two.

If \(pq\) were black, there would be at most one red edge outside the five-cycle, so at least four of its vertices would be black to both \(p,q\). Among these four there is a black edge, since red triangles are forbidden. Its endpoints together with \(p,q\) form a black four-clique in \(L\), a contradiction. Thus \(pq\) is red and is the only red edge outside the cycle. The red graph on \(L\) has exactly six edges, and \(p,q\) are black to every member of \(H\).

\begin{figure}[H]
\centering
\includegraphics[width=0.40\textwidth,height=\textheight]{figures/x-cycle.png}
\caption{The seven-vertex red graph forced by the capacity bound. All internal pairs not drawn as red edges are black.}
\end{figure}

Unlike the earlier, longer presentation of the X-line argument, this route obtains \(e_R(L)\leq6\) first and then determines the seven-vertex structure, avoiding a separate seven-cycle classification and its elimination.

\subsection{Lifting a black four-clique to a black six-clique (X4)}\label{lifting-a-black-four-clique-to-a-black-six-clique-x4}

Of the three red neighbours of \(v\) in \(L\), at most two lie in the red five-cycle, because red neighbours must be pairwise black. Thus \(v\) is red to at least one of \(p,q\); assume after relabelling that \(vp\) is red. As \(pq\) is also red, and \(p\) is black to the cycle and to \(u,z\), the remaining three red neighbours of \(p\) lie in \(P\cup Q\). At least one lies in each block, so their numbers are one and two. Exchanging the two blocks and the corresponding root vertices if needed, let \(p_0\) be the unique red neighbour of \(p\) in \(P\).

Consider the eight-vertex set

\[(P\setminus\{p_0\})\cup H.\]

For the sole purpose of applying L1, add an auxiliary vertex \(h\), red to the three members of \(P\setminus\{p_0\}\) and black to the five members of \(H\). This nine-vertex colouring contains no red triangle: the old eight vertices contain none, and the three new red neighbours of \(h\) are pairwise black. By \(R(3,4)\leq9\) it contains a black four-clique. That clique cannot include \(h\), since its five black neighbours in \(H\) contain no black triangle. A black four-clique therefore exists in the original eight-vertex set.

The vertex \(p\) is black to all eight: its only red neighbour in \(P\) was removed, and it is black to the entire cycle. The vertex \(z\) is also black to all eight, and \(pz\) is black. Adding \(p\) and then \(z\) gives a black five-clique and a black six-clique, a contradiction.

This completes the second upper-bound proof. The auxiliary vertex is only a device for invoking the nine-vertex lemma; it is not part of the final black six-clique in the original graph.

\section{The known seventeen-vertex witness and the exact value}\label{the-known-seventeen-vertex-witness-and-the-exact-value}

Either proof establishes \(R(3,6)\leq18\). To make explicit the connection to the known exact value, we include an existing seventeen-vertex lower-bound witness: the first seventeen-vertex graph6 record in McKay's catalogue of \((3,6)\)-Ramsey graphs \cite{ref5}. Its graph6 encoding is \texttt{P??GaOo\textasciigrave{}XMGsIcT?pSLaGuA?}. The red adjacency list and a Python standard-library checker are supplied in the accompanying verification materials.

Checking this record gives seventeen vertices, forty-one red edges, no red triangles, no black six-cliques and eighty-two black five-cliques. Hence the witness yields \(R(3,6)\geq18\), and either upper-bound argument yields the classical exact value

\[\boxed{R(3,6)=18.}\]

The finite computation checks only this published lower-bound witness. Neither eighteen-vertex upper-bound proof assumes an enumeration of counterexamples, a critical-graph classification, or a computational search.

\section{Comparison and further work}\label{comparison-and-further-work}

Both routes start from five-regularity and a black edge with one common red neighbour, and both use black four-cliques. Their core mechanisms, however, differ.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Aspect
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Red-edge matching
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
X-line capacity
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Root & Red edge \(uv\) & Black edge \(uz\) and common neighbour \(v\) \\
Partition & \(1+1+4+4+8\) & \(1+1+1+4+4+7\) \\
Main restriction & Exactly three matching edges & Total X-line capacity eight \\
Completion & Direct construction using unmatched vertices & Sparse seven-vertex structure and clique lifting \\
Main feature & Concentrated structure and short ending & Demand, capacity, structure and lifting \\
\end{longtable}

The three-matching proof has a particularly short deduction chain in our existing comparisons, and its known core edges can be displayed together. Although the X-line proof is not the second shortest by character count, its capacity estimate, structural consequences and clique-lifting argument are especially instructive. These considerations motivate their joint selection. This is a judgement relative to the routes examined and the stated criteria, not a theorem that these are the two globally shortest possible proofs.

Relative to Cariolaro's proof, the common degree and common-neighbour reductions are retained, but the three-matching proof does not require establishing a red four-cycle on the single-attachment vertices. The X-line proof directs attention instead to the unique red attachments to two black fours and the seven-vertex remainder. The injectivity of unique-neighbour targets in the X-line argument is also an application of the principle used in Cariolaro's Claim 2 \cite{ref3}. The distinguishing step is the joint capacity estimate for the two disjoint black four-cliques. Uzikov \cite[Sec.~7]{ref6} uses a single-root labelling argument, whose last step finds a nonedge with no common red neighbour. Kejriwal \cite{ref4} instead selects two neighbours with private vertices and forces the latter to have four common neighbours (see Kejriwal's Lean source, \texttt{R36.no\_good}). Neither completion is the three-matching or the seven-vertex capacity argument presented here. Independent Lean verification of our two routes remains future work. Further approaches include local red-degree counting, several six-vertex witnesses, global black-triangle counting and other structural reductions. Their completed proofs will be organized as individual technical documents in the website's research collection, with an accompanying survey to collect, classify and compare both our routes and those of other researchers. An exhaustive survey of the literature is not the purpose of this paper.


\begin{thebibliography}{9}
\bibitem{ref1}
G. Kéry, Ramsey egy gráfelméleti tételéről, \emph{Matematikai Lapok} \textbf{15} (1964), 204--224.

\bibitem{ref2}
S. P. Radziszowski, \emph{Small Ramsey Numbers}, Electronic Journal of Combinatorics, Dynamic Survey DS1, revision 18 (2026). \href{https://doi.org/10.37236/21}{DOI}.

\bibitem{ref3}
D. Cariolaro, On the Ramsey number \(R(3,6)\), \emph{Australasian Journal of Combinatorics} \textbf{37} (2007), 301--304. \href{https://ajc.maths.uq.edu.au/pdf/37/ajc_v37_p301.pdf}{Original article}.

\bibitem{ref4}
M. Kejriwal, \emph{Small Ramsey numbers in Lean}, arXiv:2612.04412v2 (2026). \href{https://arxiv.org/abs/2612.04412v2}{Preprint}; \href{https://github.com/mayankkejriwal/small-ramsey-lean/blob/8b95565298eb8dc503310ae7ba4ee92bc1373f85/SmallRamsey/RamseyR36.lean}{Lean source}.

\bibitem{ref5}
B. D. McKay, Ramsey graphs, Combinatorial Data. \href{https://users.cecs.anu.edu.au/~bdm/data/ramsey.html}{Catalogue}; \href{https://users.cecs.anu.edu.au/~bdm/data/r36_17.g6}{17-vertex data}.

\bibitem{ref6}
A. Uzikov, \emph{Determining Triangle Ramsey Numbers}, bachelor's thesis, National Research University Higher School of Economics, Moscow, 2020, Sec. 7, pp.~12--14. \href{https://www.hse.ru/edu/vkr/366007639}{Institutional record}.

\bibitem{ref7}
J. E. Graver and J. Yackel, Some graph theoretic results associated with Ramsey's theorem, \emph{J. Combin. Theory} \textbf{4} (1968), 125--175. \href{https://doi.org/10.1016/S0021-9800(68)80038-9}{DOI}.

\end{thebibliography}
\end{document}